\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={From the Borel map to Whitney extension on closed sets},pdfsubject={Mixed ultradifferentiable classes and the Beurling extension problem}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\J}{\mathcal J}

\newcommand{\mcQ}{\mathcal Q}
\newcommand{\mcB}{\mathcal B}

\newcommand{\jA}{j_A^\infty}
\newcommand{\maxnorm}[1]{|#1|_\infty}
\DeclareMathOperator{\dist}{dist}

\newcommand{\subexp}{\preceq}
\newcommand{\subsmall}{\triangleleft}
\newcommand{\Le}{\mathsf L}

\newcommand{\Om}{\Omega}
\newcommand{\kap}{\kappa}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={From the Borel map to Whitney extension on closed sets}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}From the Borel map to Whitney extension on closed sets\par}
\medskip
{\large Mixed ultradifferentiable classes and the Beurling extension problem\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For a nonquasianalytic logarithmically convex weight sequence,
the mixed condition at one point suffices for Whitney extension
on every closed set. A single germ with nonnegative derivatives
at the origin tests a whole box of data. We prove this without
moderate growth, stability under differentiation or regularity of
the source sequence. For a fixed bound on the jet we construct
a linear extension with explicit control of the derivative scale.
The proof uses two different truncation orders on each Whitney
cube. Their separation lets one estimate the derivatives of the
partition and the Taylor remainders by reciprocal factors.
We also give a sharp inequality showing that the two optimal
sequences in the mixed Borel problem are always equivalent.

A selection argument gives the Beurling result for countably
many target weights. For weight functions it answers a question
of Rainer. The integral condition for the Borel map suffices in
the Beurling case with exponent one, also without concavity of
the target weight. We obtain a linear extension on smaller
Roumieu classes and give a two-point test for extending values
with all positive-order derivatives prescribed to be zero.
We determine how the optimal sequence behaves under finite
intersections and exhibit a failure of simultaneous extension.
\end{abstract}

\tableofcontents

\section{The extension problem}\label{sec:intro}

If every allowed sequence of derivatives at the origin can be
realized, does the same hold for compatible derivatives on an
arbitrary closed set? We consider this question with different
growth bounds on the data and on the extension. The target
classes will be nonquasianalytic. This qualification matters
already on two points. Convergent Taylor series can be realized
as analytic germs at one point, but two unrelated constant germs
cannot be the germs of one analytic function on the line.

Here is one consequence in the weight function setting.
For a weight function $\omega$ put
\[
                 \kappa_\omega(t)=
                  \int_1^\infty\frac{\omega(tu)}{u^2}\dd u.
\]
We give precise definitions in Section~\ref{sec:bmt}.

\begin{theorem}\label{thm:bmt}
Let $\omega,\sigma$ be weight functions with
$\omega(t),\sigma(t)=o(t)$ at infinity. The following are equivalent.
\begin{enumerate}
\item There is a constant $C$ with
\begin{equation*}\tag{S}\label{eq:S}
                       \kappa_\omega(t)\le C(1+\sigma(t))
                                    \qquad(t>0).
\end{equation*}
\item For every closed $A\subset\R^d$ in every dimension,
\[
             \E^{(\sigma)}(A)\subset
                  \jA\big(\E^{(\omega)}(\R^d)\big).
\]
\item The same assertion holds with the Roumieu classes
$\E^{\{\sigma\}}$ and $\E^{\{\omega\}}$.
\end{enumerate}
Either extension assertion can be tested just on $A=\{0\}$
in $\R$. Moreover, under \eqref{eq:S}, if $\tau$ is any weight
function with $\sigma(t)=o(\tau(t))$, there is a continuous
linear extension
\begin{equation}\label{eq:smallop}
                  \E^{\{\tau\}}(A)\longrightarrow
                                      \E^{(\omega)}(\R^d).
\end{equation}
\end{theorem}

Here $\jA f=(D^\alpha f|_A)_\alpha$. On a closed set the
spaces on the left are defined by estimates on a Whitney field,
including its Taylor remainders. Realization of all such fields
is the issue.

For one point the equivalence in Theorem~\ref{thm:bmt} is
known, see Nenning, Rainer and Schindl \cite[Theorem 6.4]{NRS}
and the references there. For a concave target weight, Rainer
and Schindl \cite[Theorem 1]{RS2} give the Roumieu assertion
on compact sets. For the passage to closed sets see
\cite[Remark 4(2)]{RB}. In the Beurling case Rainer
\cite[Theorems 2 and 5]{RB} proves extension and
\eqref{eq:smallop} for a concave target under the stronger
condition obtained by replacing $u^2$ in \eqref{eq:S} by
$u^{1+r}$ for some $0<r<1$. The question whether \eqref{eq:S}
itself suffices is asked explicitly on page 3 of \cite{RB}
and after Theorem 13.6 of \cite{Survey}. We prove sufficiency
for both types without a concavity hypothesis on $\omega$.

\subsection{The result for sequences}

We include the factorial in weight sequences.
Throughout, $M_0=1$, $M_j>0$ and the quotients
$\mu_j=M_j/M_{j-1}$, $j\ge1$, are nondecreasing. We assume
nonquasianalyticity of $M$, that is,
\begin{equation}\label{eq:tail}
              R_n=R_n(M)=\sum_{j>n}\frac1{\mu_j}<\infty
                      \qquad(n\ge0).
\end{equation}
The source sequence $P$ may be any positive sequence with
$P_0=1$. We write $P\subexp V$ if $P_k\le C^{k+1} V_k$
for some $C>0$ and all $k$, and $P\subsmall V$ if
$(P_k/V_k)^{1/k}\to0$. Define
\begin{equation}\label{eq:L}
 \Le_0(M)=1,\qquad
 \Le_k(M)=\min_{0\le i\le k} M_i
                         \left(\frac{k}{R_{k-1}}\right)^{k-i}
                    \quad(k\ge1).
\end{equation}

We specify the jet norms used below. For $A\subset\R^d$ closed,
write $F=(F^\alpha)_{\alpha\in\N^d}$ for a field of continuous
functions on $A$, taking $0\in\N$. Set
\[
 T_a^m F(x)=\sum_{|\alpha|\le m}
                \frac{F^\alpha(a)}{\alpha!}(x-a)^\alpha .
\]
Use the maximum norm for distances. Denote by $\J(P,h;A)$
the space of fields satisfying, for some $B<\infty$,
\begin{align}
 |F^\alpha(a)|&\le B h^j P_j,\quad j=|\alpha|,\label{eq:value}\\
 |F^\alpha(b)-D^\alpha T_a^{k-1}F(b)|
       &\le B h^k P_k\,\frac{\maxnorm{b-a}^{k-j}}{(k-j)!},
          \quad j=|\alpha|< k,\label{eq:jet}
\end{align}
for all $a,b\in A$. The least such $B$ is the norm.
These bounds imply the usual smooth Whitney conditions by
using one extra order. Write $\mcB(M,h)$ for the analogous
space of smooth functions on $\R^d$ with
$\sup_x|D^\alpha f(x)|\le B h^j M_j$.

For $\E^{\{P\}}(A)$ we require \eqref{eq:value}--\eqref{eq:jet}
on each compact part of $A$ for some $h>0$ depending on that
part. For $\E^{(P)}(A)$ we require them there for every $h>0$.
On open sets the corresponding function spaces are defined
using just the derivative bounds on each compact subset.
The choice of norm for distances does not affect these classes.

\begin{theorem}\label{thm:seq}
For $P,M$ as above, the following are equivalent.
\begin{enumerate}
\item $P\subexp\Le(M)$.
\item Every one-dimensional sequence of class $\{P\}$ at a
point is realized by a germ of class $\{M\}$.
\item $\E^{\{P\}}(A)\subset\jA(\E^{\{M\}}(\R^d))$ for every
closed $A\subset\R^d$ and every $d$.
\item Assertions \textup{(ii)} and \textup{(iii)} hold in the
Beurling case.
\end{enumerate}
In \textup{(iv)} the one-point assertion alone is sufficient.
All the assertions are also equivalent to the existence of a
single germ $f$ of class $\{M\}$ satisfying
\begin{equation}\label{eq:major}
                         f^{(j)}(0)\ge P_j\qquad(j\ge0).
\end{equation}
\end{theorem}

The one-point condition is the mixed Borel condition of Schmets
and Valdivia \cite{SV}. The maximal sequence in this problem
was studied by Schindl \cite[Section 3]{Schindl}. Indeed
$P\subexp\Le(M)$ is the combination of $P\subexp M$ and
\[
 \exists s>0:\quad
 \sup_{k\ge1}\frac{R_{k-1}}{k}
       \max_{0\le i<k}
        \left(\frac{P_k}{s^k M_i}\right)^{1/(k-i)}<\infty .
\]
Including $i=k$ in \eqref{eq:L} changes the minimum without
that term by at most a factor $k$, by using $i=k-1$ and
$\mu_k R_{k-1}\ge1$. Our necessity proof uses
only the one-sided test \eqref{eq:major}. Sufficiency gives
the same optimal sequence on all closed sets.
We will also show that it is always equivalent to the descendant.
Section~\ref{sec:desc} gives a sharp comparison and explains
a conflict with the example in \cite[Section 4]{Schindl}.

For earlier extension results see Chaumat and Chollet \cite{CC}
and the discussion in \cite[Section 5]{RS1}. The latter paper
develops a construction for admissible weight matrices, using
the descendant of a weight. Here no moderate growth inequality
$M_{i+j}\le C^{i+j}M_iM_j$ is imposed. We do not require that
the class be stable under differentiation or that $P_k/k!$
be log-convex.

\subsection{The quantitative assertion}

\begin{theorem}\label{thm:step}
For every $d\ge1$ there is $C_d\ge1$ such that for every $M$
as in \eqref{eq:tail}, every $h>0$ and every closed
$A\subset\R^d$ there is a linear extension operator
\[
                \J(\Le(M),h;A)\longrightarrow
                          \mcB(M,C_d h)
\]
of norm at most $C_d$.
\end{theorem}

The operator can depend on $h$. We obtain one operator on smaller
spaces by choosing a common bound first. For a criterion on the
full spaces see Theorem~1.2 of the companion paper
\emph{Linear Whitney extension and complemented ideals of flat
functions}.

Two features of the proof will be useful. At distance $r$ from
$A$ we use the first index at which the tail \eqref{eq:tail}
drops below a multiple of $hr$. Indices for neighbouring cubes
can be very far apart. We use an earlier index for constructing
a cutoff and a later one for truncating a Taylor series. At an
intermediate index the growth factors for the cutoffs cancel
against the minimum in \eqref{eq:L}. The second feature concerns
the passage to the Beurling case. A countable family of target
sequences is replaced, for the given data, by one strictly
smaller sequence. The selection uses an integral of the associated
function of a sequence. The same integral will give
Theorem~\ref{thm:bmt}. For arbitrary intersections, even
uncountable ones, we obtain a test on the whole real line
in Theorem~\ref{thm:whole}.

In Section~\ref{sec:meet} we return to intersections. Two
different extensions, one for each of two targets, need not
yield a common extension. We give a precise calculation of the
optimal sequence for the intersection and an example where
the distinction is already visible for a single point.

\section{Two formulas for the optimal sequence}\label{sec:desc}

There is a simpler, strongly log-convex choice of the source
bound in Theorem~\ref{thm:seq}. In the notation of
\eqref{eq:tail}, put
\begin{equation}\label{eq:desc}
 \tau_i=\frac i{\mu_i}+R_{i-1},\qquad
 S_k=S_k(M)=\prod_{i=1}^k\frac i{\tau_i},\qquad S_0=1 .
\end{equation}
Here the sum in $R_{i-1}$ \emph{includes} $1/\mu_i$.
The descendant of \cite[Section 4]{RS1} and
\cite[Section 3.1]{Schindl} is $\tau_1^k S_k$ in this
notation. We omit the geometric normalization. The numbers
$\tau_i$ decrease to zero. Indeed
$\tau_i-\tau_{i+1}=(i+1)(1/\mu_i-1/\mu_{i+1})$ and
$i/\mu_i\to0$ by monotonicity and summability of $1/\mu_i$.
In particular $S_k/k!$ is log-convex with roots tending to
infinity.

\begin{theorem}\label{thm:desc}
For every weight satisfying \eqref{eq:tail} and every $k\ge1$,
\begin{equation}\label{eq:descsharp}
        S_k\le\Le_k(M)\le\frac{(2k)^k}{k!}S_k\le(2e)^k S_k.
\end{equation}
For each $k\ge2$ the factor $(2k)^k/k!$ is best possible.
\end{theorem}
\begin{proof}
Put $b=k/R_{k-1}$. Since the quotients are nondecreasing,
\begin{equation}\label{eq:clip}
                       \Le_k(M)=\prod_{i=1}^k\min(\mu_i,b).
\end{equation}
For $i\le k$ the two terms in $\tau_i$ separately give
$i/\tau_i\le\mu_i$ and $i/\tau_i\le b$. On the other hand
\[
         \tau_i=\frac i{\mu_i}+\sum_{j=i}^{k-1}\frac1{\mu_j}
                     +R_{k-1}\le\frac{k}{\mu_i}+R_{k-1}.
\]
Consequently $\tau_i\min(\mu_i,b)\le 2k$. Multiply these
inequalities. For sharpness, set $\mu_i=1$ for $i\le k$
and $\mu_{k+j}=(k/(k-1))^j$ for $j\ge1$. Then $R_{k-1}=k$,
$b=1$ and all $\tau_i$ for $i\le k$ equal $2k$.
\end{proof}

\subsection{Comparison with the proposed counterexample}

For precision we refer to \cite{Schindl} in arXiv version 2.
Its (3.1), with $s=1$, takes the minimum over $i<k$.
Denote that sequence by $L^1$. As noted in Section~\ref{sec:intro},
\[
          \Le_k(M)\le L^1_k\le k\Le_k(M)\qquad(k\ge1).
\]
Its general $L^s_k$ is $s^k L^1_k$. Thus \eqref{eq:descsharp}
implies equivalence, in both directions of $\subexp$, between
these sequences and the descendant for every nonquasianalytic
log-convex weight. This removes the additional hypothesis in
the comparison of \cite[Section 3.3]{Schindl} and contradicts
the proposed separation in Section 4 there. The one-point
characterization and the maximality of $L^1$ are unaffected.

Here is a direct check of the conflict in that construction.
Use its letters, writing $p=p_i$, $q=q_i$, $r=p_{i+1}$,
$a=a_i$ and $\nu_j$ for the quotients. Thus $2<p<q<r$.
By (4.7) and (4.14) on page 19 of \cite{Schindl},
\begin{equation}\label{eq:conflict}
        r-2<(q-p)a,\qquad
        \nu_{q+1}=\cdots=\nu_r=a\nu_q .
\end{equation}
In particular the proposed sufficient inequality on page 20
for requirement (II) would give
$(r-q)/a>A_iq-1$, although $(r-q)/a<q-p$ and $A_i\ge1$.

Even retaining the entire tail cannot restore (II). Indeed
requirement (I) at $p_{i+1}$ says
$\nu_r\sum_{j\ge r}1/\nu_j<r$. Hence
\[
 \nu_q\sum_{j\ge q}\frac1{\nu_j}
     <1+\frac{r-q-1}{a}+\frac{r}{a}
     =1+\frac{2r-q-1}{a}
     <1+2(q-p)<2q.
\]
We used \eqref{eq:conflict} and $q>3$. Requirement (II) would
make the left side greater than $A_iq$, with $A_i$ tending to
infinity in (4.12). These requirements are incompatible.

\section{The derivative cost at one scale}\label{sec:cost}

We prove Theorem~\ref{thm:step} in Sections~\ref{sec:cost}--\ref{sec:assembly}.
For $s>0$ put
\begin{equation}\label{eq:order}
 n=n(s)=\min\{m\ge0:R_m<s\},\qquad
 d_i=d_i(s)=\max\{\mu_i,n/s\},\qquad
 D_j(s)=\prod_{i=1}^j d_i(s).
\end{equation}
We take $D_0=1$. Put
\begin{equation}\label{eq:Z}
 Z(s)=
 \begin{cases}
    \displaystyle\min_{0\le i\le n}M_i(s/n)^i,&n>0,\\
    1,&n=0 .
 \end{cases}
\end{equation}
The quantities $n(s)$ and $d_i(s)$ are nonincreasing in $s$.
As $s$ decreases to zero the order $n(s)$ tends to infinity.
When $n>0$ we have $R_n<s\le R_{n-1}$, so that
\begin{equation}\label{eq:match}
                    \Le_n(M)\le (n/s)^n Z(s).
\end{equation}

\begin{lemma}\label{lem:cost}
For every $s>0$,
\begin{align}
       &\sum_{i\ge1}\frac1{d_i(s)}\le 2s,\qquad
                  d_i(s)\ge \frac i{2s},\label{eq:cost1}\\
       &D_j(s)\,Z(s)\le e^{n(s)}M_j\qquad (j\ge0).
                                                \label{eq:cost2}
\end{align}
Also $D_jD_l\le D_{j+l}$ at a common scale.
\end{lemma}

\begin{proof}
The first $n$ terms of the sum cost at most $s$, and the rest
at most $R_n$. Since $d_i$ is nondecreasing, $i/d_i$ is at
most the sum, and the last assertion holds as well.

For $n>0$, in the first $n$ positions the factors
$d_i/\mu_i$ exceeding one form an initial interval. Their
product is
\[
          \max_{0\le l\le n}\frac{(n/s)^l}{M_l}=\frac1{Z(s)}.
\]
For $a\ge1$ we have $a/\mu_{n+a}\le R_n<s$. Thus the remaining
factors are bounded by $\max(1,n/a)$ at position $n+a$.
They cost at most $n^n/n!\le e^n$, proving \eqref{eq:cost2}.
For $n=0$ we have $D_j=M_j$.
\end{proof}

In particular, the loss in \eqref{eq:cost2} is exponential
in the chosen order, even if a single quotient of the weight
jumps by much more. By \eqref{eq:cost1} we also have
\begin{equation}\label{eq:factorial}
                         j!\le (2s)^j D_j(s).
\end{equation}
This will put estimates for the differentiated polynomials
and for the cutoffs on the same scale.

\section{Cutoffs and the two truncation orders}\label{sec:partition}

Fix a nonempty proper closed $A\subset\R^d$ and use the maximum
norm. Let $\mcQ$ be the maximal dyadic cubes $Q$ of side $l_Q$
satisfying
\[
                         \dist(Q,A)\ge4l_Q .
\]
Use closed cubes with disjoint interiors. They cover the
complement of $A$, since small cubes containing a fixed exterior
point qualify and sufficiently large ones do not. Write $Q^*$
for the concentric cube of side $5l_Q/4$. For $x\in Q^*$ and
$r=\dist(x,A)$, failure of the condition for the parent gives
\begin{equation}\label{eq:geometry}
           3l_Q<r<11l_Q,\qquad \maxnorm{x-a_Q}\le 2r,
\end{equation}
where $a_Q\in A$ is nearest to the centre of $Q$. In fact
$x$ is within $l_Q/8$ of $Q$, and the parent has diameter $2l_Q$.
The enlarged cubes are locally finite off $A$, with at most
$N_d$ through any point by disjointness of the interiors and
\eqref{eq:geometry}.

For the fixed $h$ in Theorem~\ref{thm:step} set
\begin{equation}\label{eq:H}
                   H=2^{14} d h .
\end{equation}
Associate two orders to $Q$,
\[
            n_Q^-=n(12H l_Q),\qquad n_Q^+=n(H l_Q).
\]
The first controls the cutoff and the second the polynomial.
At $x\in Q^*$ set $s=Hr$ and $n=n(s)$. Then
\begin{equation}\label{eq:sandwich}
                  n_Q^-\le n\le n_Q^+,\qquad
                        d_i(12H l_Q)\le d_i(s).
\end{equation}
No comparison in the other direction will be used.

\begin{lemma}\label{lem:partition}
There is a smooth partition of unity $(\chi_Q)_{Q\in\mcQ}$
on $\R^d\setminus A$, supported in the interiors of the $Q^*$,
such that for $x\in Q^*$ and $j=|\alpha|$,
\begin{equation}\label{eq:part}
                  |D^\alpha\chi_Q(x)|\le
                              (C_d H)^j D_j(Hr).
\end{equation}
Here and in the proof of Theorem~\ref{thm:step}, constants
$C_d$ may increase and depend only on $d$.
\end{lemma}
\begin{proof}
In each coordinate take the indicator of the concentric
interval of length $9l_Q/8$. Convolve with the uniform
probabilities on centred intervals of lengths
\[
                   \delta_i=\frac1{512 H d_i(12H l_Q)}
                                      \quad(i\ge1).
\]
By \eqref{eq:cost1} their sum is at most $24l_Q/512<l_Q/8$.
The resulting function takes values between zero and one, is
one on a neighbourhood of the original interval of length
$l_Q$, and is supported inside the interval of length $5l_Q/4$.
Its $j$th derivative has absolute value at most
\[
                    \prod_{i=1}^j(2/\delta_i)
                         =(1024H)^j D_j(12H l_Q).
\]
Indeed the infinite convolution is the law of an absolutely
convergent sum. Differentiate the first $j$ densities once
each as distributions. The indicated factors are their total
variation norms. The next density convolved with the indicator
gives continuity and the remaining probabilities preserve the
bound. This is the usual convolution construction of cutoffs,
see \cite[Section 3]{Survey}.

Take the product in the $d$ coordinates and call it $b_Q$.
By \eqref{eq:sandwich} and Lemma~\ref{lem:cost}, it satisfies
\eqref{eq:part} with constant 1024. In a fixed enumeration put
\[
                   \chi_Q=b_Q\prod_{U<Q}(1-b_U).
\]
The sum is one since some $b_Q$ equals one at each point.
At a fixed $x$, at most $N_d$ factors matter. Their derivatives
are all estimated with \emph{the same} $D_j(Hr)$. The product
rule and $D_iD_j\le D_{i+j}$ give \eqref{eq:part} with constant
$1024 N_d$.
\end{proof}

\section{Comparing neighbouring polynomials}\label{sec:poly}

Suppose $F\in\J(\Le(M),h;A)$ with norm at most $B$.
For $Q\in\mcQ$ use
\begin{equation}\label{eq:pQ}
         P_Q=T_{a_Q}^{p_Q}F,\qquad p_Q=\max(0,n_Q^+-1).
\end{equation}
For $x\in Q^*$ retain $r=\dist(x,A)$, $s=Hr$ and $n=n(s)$.
Whenever $1\le k\le p_Q$ we have
$R_{k-1}\ge H l_Q\ge Hr/11$. Thus for \emph{every}
$i\le k$, \eqref{eq:L} gives
\begin{equation}\label{eq:each}
              \Le_k(M)\le M_i(11k/(Hr))^{k-i}.
\end{equation}
The same estimate holds for $k=n$ if $n>0$ by \eqref{eq:order},
even when $p_Q=n-1$.

\begin{lemma}\label{lem:single}
For $j=|\alpha|$ we have
\[
                   |D^\alpha P_Q(x)|\le 2B(eh)^j M_j.
\]
For fixed $\alpha$, $D^\alpha P_Q(x)-F^\alpha(a_Q)$ tends to
zero uniformly as $r\downarrow0$ over $x\in Q^*$.
\end{lemma}
\begin{proof}
For $j\le k\le p_Q$, $k\ge1$, the differentiated contribution
from degree $k$ is bounded by
\[
 B h^k\Le_k(M)\frac{(2dr)^{k-j}}{(k-j)!}
  \le B M_j(eh)^j (22 e d h/H)^{k-j}.
\]
Here the sum over the multiindices of degree $k-j$ is bounded
by the multinomial formula. Use \eqref{eq:each} at $i=j$ and
$k^{k-j}/(k-j)!\le e^k$. For $j=k=0$ the term is bounded by $B$.
Summing gives the first claim. For the second, $p_Q$ tends
uniformly to infinity as $r\downarrow0$. Each fixed term
of degree $k>j$ tends to zero by the bound on the left.
The bound on the right gives a summable majorant.
\end{proof}

We estimate all derivatives of a difference of polynomials at
once. For $x\in\R^d$, $r>0$, put
\[
           [P]_{x,r}=\sum_\alpha |D^\alpha P(x)|\,
                                     \frac{r^{|\alpha|}}{\alpha!}.
\]
Expansion at $a$ and the binomial formula in each variable give
\begin{equation}\label{eq:translate}
                  [P]_{x,r}\le [P]_{a,r+\maxnorm{x-a}} .
\end{equation}
Indeed the contribution of $(\,\cdot\,-a)^\beta$ to the left
is $\prod_i(r+|x_i-a_i|)^{\beta_i}$. This estimate also works
for vector coefficients, with a seminorm in place of absolute
value.

\begin{lemma}\label{lem:diff}
If $x\in Q^*\cap U^*$, then
\begin{equation}\label{eq:diff}
        [P_Q-P_U]_{x,r}
                \le 8B\,\eta^n Z(s),\qquad
                       \eta=77 e d h/H<1/32 .
\end{equation}
\end{lemma}
\begin{proof}
First suppose $n>0$. Both degrees in \eqref{eq:pQ} are at
least $n-1$. Compare the parts through degree $n-1$,
each expanded at its own anchor. Expand their difference
at $a_U$. The coefficient bounds follow from \eqref{eq:jet}
with $k=n$. Since the anchors are within $4r$ of each other
and $r+\maxnorm{x-a_U}\le3r$, \eqref{eq:translate} gives
\begin{align*}
 [T_{a_Q}^{n-1}F-T_{a_U}^{n-1}F]_{x,r}
 &\le B h^n\Le_n(M)
    \sum_{j=0}^{n-1}\frac{(4r)^{n-j}(3dr)^j}{(n-j)!\,j!}\\
 &\le B h^n\Le_n(M)\frac{(7dr)^n}{n!}.
\end{align*}
Each remaining term of degree $k\ge n$ on either side
contributes at most $B h^k\Le_k(M)(3dr)^k/k!$.

For every such $k$, including $n$, and every $0\le i\le n$,
\begin{equation}\label{eq:matchall}
 h^k\Le_k(M)\frac{(7dr)^k}{k!}
 \le \left(\frac{77e d h}{H}\right)^k M_i(Hr/n)^i .
\end{equation}
Indeed insert \eqref{eq:each}, use $k^k/k!\le e^k$ and
$Hr/(11k)\le Hr/n$. Take the minimum over $i$. Summing the two
geometric series gives \eqref{eq:diff}. When $n=0$ use $B$
for each constant term, and \eqref{eq:each} at $i=0$ for the
remaining terms, giving the same conclusion with $Z=1$.
\end{proof}

By the definition of $[\,\cdot\,]_{x,r}$, the inequality
$\alpha!\le j!$ for $|\alpha|=j$, and \eqref{eq:factorial},
we obtain
\begin{equation}\label{eq:cauchy}
 \begin{split}
 |D^\alpha(P_Q-P_U)(x)|
 &\le 8B\,\eta^n Z(s)\,j!r^{-j}\\
 &\le 8B\,\eta^n Z(s)(2H)^j D_j(s).
 \end{split}
\end{equation}
In particular high orders of differentiation do not require
any shift of the sequence $M$.

\section{The extension and the estimates on the closed set}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:step}]
Put
\[
 f(x)=
 \begin{cases}
   F^0(x),&x\in A,\\
   \displaystyle\sum_{Q\in\mcQ}\chi_Q(x)P_Q(x),&x\notin A.
 \end{cases}
\]
The choices in the construction up to \eqref{eq:pQ} are
independent of $F$. At $x\notin A$ take any $U$ with $x\in U^*$.
Locally we can write
\[
                    f=P_U+\sum_Q\chi_Q(P_Q-P_U).
\]
At $x$ there are at most $N_d$ terms to consider. For
$|\alpha|=j$ use \eqref{eq:part}, \eqref{eq:cauchy} and
$D_i D_{j-i}\le D_j$ at the common scale $s=Hr$. The product
rule gives
\begin{align}
 |D^\alpha(f-P_U)(x)|
 &\le 8N_d B\,\eta^n Z(s)\,(C_d H)^j D_j(s)\notag\\
 &\le 8N_d B\,(e\eta)^n(C_d H)^j M_j .\label{eq:cancel}
\end{align}
The last line is \eqref{eq:cost2}. Together with
Lemma~\ref{lem:single} and \eqref{eq:H} this gives the required
derivative bounds off $A$.

For each $\alpha$ extend $D^\alpha f$ from the complement by
$F^\alpha$ on $A$, denoting the resulting function by $g_\alpha$.
It is continuous. Indeed, as $x$ tends to $a\in A$ from outside,
$a_U$ tends to $a$ and $n(Hr)\to\infty$. Apply
\eqref{eq:cancel} with $e\eta<1$ and the second assertion of
Lemma~\ref{lem:single}.

For clarity, we verify differentiation at $a$ as well. Write
$G_\alpha=(g_{\alpha+e_i})_{i=1}^d$. For $y$ near $a$ let $b$
be the last point of $[a,y]$ in $A$, allowing $b=y$.
By \eqref{eq:jet} with $k=|\alpha|+2$,
\[
        g_\alpha(b)-g_\alpha(a)
               =G_\alpha(a)\cdot(b-a)+O(\maxnorm{b-a}^2).
\]
On the remaining segment integrate $G_\alpha$ from $b$ to $y$,
initially omitting the endpoint $b$ and using continuity there.
This gives
\[
        g_\alpha(y)-g_\alpha(b)
               =G_\alpha(a)\cdot(y-b)+o(\maxnorm{y-a}).
\]
Thus $g_\alpha$ has derivative $G_\alpha$. Induction gives
$\jA f=F$ and smoothness on the whole space. On $A$ the norm
bound follows from $\Le_j(M)\le M_j$.
For $A=\R^d$ the same differentiation argument applies directly,
and for $A=\varnothing$ take the zero map.
\end{proof}

The order separation in \eqref{eq:sandwich} can also be seen
in the extreme case of a very long interval of nearly constant
quotients. The degree on one cube can then greatly exceed that
on its neighbour. The degrees above $n-1$ were estimated
individually using $R_{k-1}$, while the derivative estimates
of the partition used only the smaller orders. The number of
intervening degrees did not enter the bound.
\section{A single nonnegative jet}\label{sec:point}

For necessity there is no need to realize all the choices of
signs and then extract uniform bounds. It suffices to realize
one nonnegative sequence. The reason is that the propagation
argument of Bang, cf.\ \cite[proof of Theorem 5.1]{Survey}, can
be used on just one side of the derivative estimates.

\begin{lemma}\label{lem:bang}
Let $g$ be smooth on a neighbourhood of $[0,t]$, with
$|g^{(j)}|\le C h^j M_j$ on that interval. If $g^{(j)}(0)\le0$ for all
$j$ and $4ht<R_n$, then
\begin{equation}\label{eq:bang}
                         g^{(j)}(t)\le C\,2^{j-n} h^j M_j
                                      \qquad(j\ge0).
\end{equation}
In fact it suffices that $g^{(j)}(0)\le0$ for $j\le m$,
where $m\ge n$ and $4ht\le\sum_{i=n+1}^m1/\mu_i$.
For a flat jet the estimate holds with absolute values.
\end{lemma}
\begin{proof}
Take $C>0$ and write
$v_j=g^{(j)}/(C(2h)^j M_j)$. Then $v_j\le2^{-j}$ and
$v_j'=2h\mu_{j+1}v_{j+1}$. Suppose $v_j(x)\le2^{-l}$
for all $j$, $l\ge1$. On moving to the right by at most
$1/(4h\mu_l)$ within $[0,t]$, all $v_j$ stay at most
$2^{1-l}$. This holds for $j\ge l-1$ by the original bounds.
For $j<l-1$ work downwards in the index, using the upper
bound on $v_{j+1}$ to bound the increase of $v_j$ by
$2h\mu_l\,2^{1-l}/(4h\mu_l)=2^{-l}$.

Choose $m$ as indicated. At zero $v_j\le 2^{-m}$ by the
sign assumption for $j\le m$ and the size bound otherwise.
Take the indicated steps through $l=m,m-1,\ldots,n+1$,
stopping upon reaching $t$. This gives $v_j(t)\le2^{-n}$.
For a flat jet apply the result to both $g$ and $-g$.
\end{proof}

\begin{lemma}\label{lem:mono}
Let $n\ge1$, $t=R_{n-1}/(16h)$ and suppose
$|f^{(j)}|\le B h^j M_j$ on $[0,t]$. If $f^{(j)}(0)\ge0$
for all $j$, then
\begin{equation}\label{eq:mono}
                   f^{(n)}(0)\le 3B(16h)^n\Le_n(M).
\end{equation}
It suffices to assume the signs through any order $m\ge n$
with $R_m\le R_{n-1}/4$.
\end{lemma}
\begin{proof}
If $R_n\le R_{n-1}/2$, then $\mu_n\le 2/R_{n-1}$, so
$M_n\le M_i(2/R_{n-1})^{n-i}$ for every $i\le n$. The
derivative bound at zero suffices. Otherwise
$R_n-R_m\ge R_{n-1}/4=4ht$.
Put $a=f^{(n)}(0)$, $T(x)=a x^n/n!$ and
\[
                    D=\max_{0\le j\le n}
                        \frac{T^{(j)}(t)}{h^j M_j}.
\]
All derivatives of $T$ are nonnegative and nondecreasing on
$[0,t]$. Thus $T-f$ satisfies Lemma~\ref{lem:bang} with
$C=B+D$, since its derivatives at zero through order $m$
are nonpositive. It follows that the terms defining $D$ with
$j<n$ are at most $B+(B+D)/2$. The term for $j=n$ is at most
$B$ by evaluation at zero. Hence $D\le3B$. For every $i\le n$,
\[
 a\le3B h^i M_i(n-i)!\,(16h/R_{n-1})^{n-i}
      \le3B(16h)^n M_i(n/R_{n-1})^{n-i}.
\]
Take the minimum.
\end{proof}

For a sequence $p=(p_j)_{j\ge0}$ of nonnegative real numbers let
\[
                          K(p)=\prod_{j\ge0}[-p_j,p_j].
\]
Our comparison notation also allows zero entries on the left.

\begin{proposition}\label{prop:box}
Suppose $f^{(j)}(0)\ge p_j$ for all $j$.
\begin{enumerate}
\item If $f$ is a germ of class $\{M\}$, then
$p\subexp\Le(M)$.
\item If $f$ is a germ of class $(M)$, then $p\subsmall\Le(M)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Use the derivative bounds on a fixed interval to the right of
zero. For each admissible $h$ all sufficiently large $n$ give
$t$ inside this interval. By \eqref{eq:mono},
$\limsup_n(p_n/\Le_n(M))^{1/n}\le16h$. In (ii) we may take
$h$ arbitrarily small.
\end{proof}

\begin{remark}\label{rem:qa}
If $\sum1/\mu_j=\infty$, take any fixed $t>0$ with the
derivative bounds on $[0,t]$. The finite version of
Lemma~\ref{lem:bang} still applies to $T-f$ with $T$ as above
and nonnegative data at every order. Let the final propagation
index in \eqref{eq:bang} tend to infinity. This gives
\[
                   p_n t^n/n!\le f^{(n)}(0)t^n/n!\le f(t)
                                  \qquad(n\ge0).
\]
This is the positivity phenomenon in the quasianalytic case,
see also \cite[Propositions 4.3 and 4.5]{ES}. In particular
a sequence with $(p_n/n!)^{1/n}$ unbounded cannot be majorized
by a jet in any such class.
\end{remark}

\section{An integral and the optimal growth sequence}\label{sec:dual}

For a normalized log-convex sequence $M$ with
$M_j^{1/j}\to\infty$, write
\[
 \Om_M(t)=\log\sup_{j\ge0}\frac{t^j}{M_j},\qquad
 \kap_M(t)=\int_1^\infty\frac{\Om_M(tu)}{u^2}\dd u,\qquad t>0.
\]
We use $\kap_M$ here for $\kap_{\Om_M}$. The identity
$M_j=\sup_{t>0} t^j\exp(-\Om_M(t))$ follows by taking
$t=\mu_j$ for $j\ge1$ and $0<t\le\mu_1$ for $j=0$. Also
\begin{equation}\label{eq:b}
 \Om_M(t)=\sum_{j\ge1}\log^+(t/\mu_j),\qquad
 \kap_M(t)=\sum_{j\ge1} b(t/\mu_j),\qquad
 b(z)=\begin{cases}z,&0<z\le1,\\1+\log z,&z\ge1.\end{cases}
\end{equation}
Indeed the maximum uses precisely the quotients below $t$,
up to ties. Integrating each summand gives the second formula.
Thus finiteness of $\kap_M$ at any positive point is equivalent
to \eqref{eq:tail}. Conversely, the assumptions in
\eqref{eq:tail} always give $M_j^{1/j}\to\infty$.

The relevance of this integral to optimal growth for the Borel
map is known, see \cite{NRS,Schindl}. We need the following
comparison with constants independent of the weight, including
a specific point where to evaluate the supremum.

\begin{lemma}\label{lem:dual}
For $k\ge1$ put $v_k=\min(\mu_k,k/R_{k-1})$. Then
\begin{equation}\label{eq:dual}
 e^{-2k}\Le_k(M)\le v_k^k e^{-\kap_M(v_k)}
      \le Q_k(M):=\sup_{t>0}t^k e^{-\kap_M(t)}\le\Le_k(M).
\end{equation}
Also $Q_0(M)=1$.
\end{lemma}
\begin{proof}
For $t\ge\mu_k$ the first $k$ summands of $\kap_M(t)$ grow
exactly as $k\log t$ up to a constant, and the others are
nondecreasing. For $t\le\mu_k$ we have, for all $0\le i\le k$,
\[
              \kap_M(t)\ge i\log t-\log M_i+tR_{k-1}.
\]
For $i=k$ this uses $\log(t/\mu_k)\le0$, so the $k$th
summand is charged only once. Maximizing
$t^{k-i}\exp(-tR_{k-1})$ gives the upper bound in
\eqref{eq:dual}.

For $v=v_k$, the terms of \eqref{eq:b} before $k$ contribute
at most $\Om_M(v)+k-1$ and the rest give $vR_{k-1}\le k$.
Moreover,
\[
                v^k e^{-\Om_M(v)}=\min_{0\le i\le k}
                                    M_i v^{k-i}=\Le_k(M).
\]
When $v=\mu_k$ and $k/R_{k-1}>\mu_k$, both minima equal
$M_k$. This proves the lower bound. Finally
$\kap_M(t)=tR_0$ for $t\le\mu_1$.
\end{proof}

In particular $Q(M)$ is a log-convex representative of the
growth in \eqref{eq:L}. Both the value comparison and the
choice of a testing point in \eqref{eq:dual} will be useful
in passing to many target weights.

\begin{remark}\label{rem:shift}
One should distinguish $Q$ in \eqref{eq:dual} from a variant
used in the moment problem. The construction in
\cite[Section 3.2]{Moment} adds $\log(1+t^2)$ to $\Om_M$
before integration. For that choice write
\[
             K_j=\sup_{t\ge1} t^j
                \exp\big(-\kap_M(t)-
                   \int_1^\infty\log(1+t^2u^2)\dd u/u^2\big).
\]
Changing the resulting exponent by a bounded function does
not affect equivalence. On $t\ge1$ the extra integral lies
between $2\log t+2$ and $2\log t+2+\log2$. Hence $K_{j+2}$
and $Q_j(M)$ are within fixed factors, since for large $j$
the latter supremum can be taken on $t\ge1$ by testing at
$t=2$. By \eqref{eq:descsharp} and \eqref{eq:dual}, $K$ is
equivalent to $S$ exactly when $S_{j+1}\le C^{j+1}S_j$
for some $C$. Indeed a bound on a two-index shift gives
the one-index bound by eventual monotonicity. This specifies
the effect of the shift in the comparison of
\cite[Theorem 5.6]{Moment}. For example $\mu_j=e^{j^2}$
gives $R_{j-1}\le 2/\mu_j$ and $j/\tau_j\ge\mu_j/3$,
so the shift matters.
\end{remark}

\section{Selecting one weight for countably many bounds}\label{sec:selection}

In the Beurling problem it is important to find a single
extension satisfying all the bounds. A separate construction
at every scale would not do this.

\begin{theorem}\label{thm:select}
Let $M^l$, $l\ge1$, satisfy \eqref{eq:tail}, with
$M^{l+1}_j\le M^l_j$ for all $j,l$. Suppose that
$p\subsmall\Le(M^l)$ for each $l$. There exists a normalized
log-convex nonquasianalytic weight $U$ such that
\begin{equation}\label{eq:selection}
                p\subexp\Le(U),\qquad U\subsmall M^l
                                      \quad\text{for every }l .
\end{equation}
The quotients of the different $M^l$ need not be ordered.
\end{theorem}
\begin{proof}
Choose positive integers $r(k)\to\infty$ so slowly that,
for all large $k$, writing $r=r(k)$,
\begin{equation}\label{eq:r}
                           p_k\le r^{-k}\Le_k(M^r).
\end{equation}
For example, take increasing thresholds beyond which this
inequality holds for each fixed $r$ and advance one step at
each threshold. Put $t_k=v_k(M^r)/r$ for $k\ge1$, using
Lemma~\ref{lem:dual}. Consider
\[
 B_l(t)=\big(\Om_{M^l}(lt)-c_l\big)_+,\qquad
                    \Om_*(t)=\sup_{l\ge1} B_l(t).
\]
For any nonnegative function $B$ write
$\mathcal I B(t)=\int_1^\infty B(tu)\dd u/u^2$.
Choose $c_l>0$ large enough that $B_l=0$ on $(0,l]$ and
\[
                 \mathcal I B_l(t)\le 2^{-l}
       \quad\text{at }t=1\text{ and at all }t_k\text{ with }r(k)<l .
\]
These are finitely many conditions, possible by dominated
convergence and $\kap_{M^l}(lt)<\infty$. The supremum
defining $\Om_*$ is locally finite. In particular
$\mathcal I\Om_*(1)<\infty$. For $l\le r$ we have
$B_l(t)\le\Om_{M^r}(rt)$ by the termwise ordering. Taking
the maximum of these terms and bounding the remaining ones
by their sum gives
\begin{equation}\label{eq:star}
             \mathcal I\Om_*(t_k)
                     \le\kap_{M^r}(r t_k)+1 .
\end{equation}

Set $U_j=\sup_{t>0}t^j\exp(-\Om_*(t))$. These numbers are
positive, with
\[
                U_j\le e^{c_l}l^{-j} M^l_j
                             \qquad\text{for every }l .
\]
In particular they are finite and $U\subsmall M^a$ for every
fixed $a$, by taking $l\ge a$ arbitrarily large. Also
$U_0=1$, $U$ is log-convex and $U_j^{1/j}\to\infty$, the
last fact following by testing any fixed $t>0$. By definition
$\Om_U\le\Om_*$ and hence $\kap_U(1)<\infty$. This gives
nonquasianalyticity by \eqref{eq:b}. Finally, by
\eqref{eq:dual} and \eqref{eq:star},
\[
 \Le_k(U)\ge t_k^k e^{-\kap_U(t_k)}
       \ge e^{-1}r^{-k} v_k(M^r)^k e^{-\kap_{M^r}(v_k(M^r))}
       \ge e^{-1-2k} r^{-k}\Le_k(M^r).
\]
Together with \eqref{eq:r} this proves \eqref{eq:selection}.
\end{proof}

\paragraph{A discrete version.}
One can replace $\mathcal I$ in the selection argument by
\[
           \mathcal D B(t)=\sum_{j\ge0} 2^{-j-1} B(2^j t).
\]
Indeed the piecewise formula in \eqref{eq:b} gives
$\log^+ x\le 2b(x)-b(2x)\le\log^+(2x)$.
Summing at dyadic scales with the displayed coefficients
telescopes, since $2^{-j}b(2^jx)\to0$. Thus
\[
     \kap_M(t/2)\le\mathcal D\Om_M(t)\le\kap_M(t).
\]
This works even before nonquasianalyticity is known, by first
summing over a finite number of quotients. For each test
point the penalties $c_l$ now need only remove enough initial
terms of a convergent series. The resulting bound in
\eqref{eq:star} controls $\kap_U(t_k/2)$, so the final test
at $t_k/2$ costs one additional factor $2^k$.

\subsection{Removing the ordering assumption for intersections}

For finitely many weights satisfying \eqref{eq:tail}, let
\begin{equation}\label{eq:meet}
 X_j=\min_{i\le l} M^i_j,\quad
 V(t)=\max_{1\le i\le l}\Om_{M^i}(t),\quad
 W^l_j=\sup_{t>0} t^j e^{-V(t)},
\end{equation}
where indices of weights start at $1$. Then $W^l\le X$
and $\Om_{W^l}=V$. In fact the definition gives
$\Om_{W^l}\le V$ and $W^l\le X$ gives the reverse inequality.
As in the last proof, $W^l$ is normalized and log-convex
with roots tending to infinity. Since $\mathcal I V(1)$ is
at most the sum of the $l$ integrals, $W^l$ is
nonquasianalytic. The $W^l$ are termwise nonincreasing in $l$.

We recall two elementary facts to clarify the use of this
regularization.

\begin{lemma}\label{lem:cut}
For any weight $M$ satisfying \eqref{eq:tail}, inside any
open cube one can choose a compactly supported cutoff of
class $\E^{(M)}$, between zero and one and equal to one
on a given smaller concentric closed cube.
\end{lemma}
\begin{proof}
Choose $a_j\ge1$ tending to infinity so slowly that
$\sum_j a_j/\mu_j<\infty$, for example by grouping successive
tails of sum at most $2^{-m}$ and using the multiplier $m$.
Use lengths $c a_j/\mu_j$ in the convolution construction of
Lemma~\ref{lem:partition}, with $c>0$ small. In one dimension
the derivative bound is $(2/c)^j M_j/\prod_{i=1}^j a_i$,
which works for every derivative scale with an appropriate
prefactor. Take products in the coordinates using
$M_iM_j\le M_{i+j}$. The same product inequality and
Leibniz's rule show that multiplication is continuous in this
class, estimating both factors at half the desired scale.
\end{proof}

\begin{lemma}\label{lem:finite}
For one-dimensional germs,
\[
                       \bigcap_{i=1}^l\E^{(M^i)}=\E^{(W^l)},\qquad
                 \bigcap_{i=1}^l\E^{\{M^i\}}=\E^{\{W^l\}}.
\]
\end{lemma}
\begin{proof}
Only inclusion from left to right needs proof. Start with the
Beurling case. Multiply the germ on a common interval by a cutoff of class $\E^{(W^l)}$
equal to one near the base point, then extend by zero.
The function $f$ so obtained satisfies for each $h>0$
\begin{equation}\label{eq:X}
          \|f^{(i)}\|_\infty\le C_h h^i X_i\qquad(i\ge0)
\end{equation}
on the whole line, since $W^l\le M^a$ for each $a\le l$.

For completeness, a simple interpolation estimate suffices
here. If $\|g\|_\infty,\|g^{(m)}\|_\infty\le1$ on the line,
then
\begin{equation}\label{eq:kol}
                \|g^{(b)}\|_\infty\le2(2e^2)^b
                            \qquad (1\le b<m).
\end{equation}
Indeed at any $x$ take the Taylor polynomial of degree $m-1$
and set $P(z)$ equal to its value at $x+mz/(2e)$. The
remainder bound gives $|P|\le2$ on $[-1,1]$. For complex $z$,
choose $w$ with $0<|w|\le1$ and $z=(w+w^{-1})/2$.
The maximum principle applied on the unit disc to
$w^m P((w+w^{-1})/2)$ gives
\[
                    |P(z)|\le2(|z|+\sqrt{1+|z|^2})^m
                              \le2e^{m|z|}.
\]
Cauchy's estimate at radius $b/m$ proves \eqref{eq:kol}
after scaling back.

For each $j\ge1$ the supremum in \eqref{eq:meet} is attained.
In the variable $\log t$, $V(t)$ is the locally finite upper
envelope of the lines $i\log t-\log X_i$. At a maximizing
point there are active indices $a\le j\le a+m$ bracketing
$j$, by the left and right slopes. Thus either $W^l_j=X_j$
or, writing $b=j-a$ with $0<b<m$,
\[
                        W^l_j=X_a^{1-b/m}X_{a+m}^{b/m}.
\]
In the second case apply \eqref{eq:kol} to $f^{(a)}$ rescaled
in argument and amplitude so that the two bounds in
\eqref{eq:X} at $a,a+m$ are one. This gives
$\|f^{(j)}\|_\infty\le2 C_h(2e^2 h)^j W^l_j$.
Since $h>0$ was arbitrary, the Beurling assertion follows.
For the Roumieu case take the largest of the finitely many
scales in \eqref{eq:X} and apply the very same estimate.
\end{proof}

\section{From a box at a point to a space of jets}\label{sec:boxes}

Define the profile $p(F;A)$ of a field to have entry $k$ equal
to the larger of
\[
 \sup_{a\in A,\ |\alpha|=k}|F^\alpha(a)|,\qquad
 \sup_{\substack{a,b\in A,\ a\ne b\\|\alpha|<k}}
   \frac{(k-|\alpha|)!\,|F^\alpha(b)-D^\alpha T^{k-1}_aF(b)|}
        {\maxnorm{b-a}^{k-|\alpha|}} .
\]
An empty supremum here is zero. For nonnegative finite $p$ let
$\J[p;A]$ have norm the least $B$ such that $p(F;A)\le B p$
termwise. In this notation $\J(P,h;A)=\J[(h^k P_k)_k;A]$.
For one point in one dimension the unit ball of $\J[p;A]$
is exactly $K(p)$.

\begin{theorem}\label{thm:boxes}
Let $(M^l)_{l\ge1}$ be any countable family satisfying
\eqref{eq:tail}, without an ordering assumption. Let $p$ be
as above.
\begin{enumerate}
\item Realization of every element of $K(p)$ by a germ in
the union of the $\E^{\{M^l\}}$ is equivalent to
$p\subexp\Le(M^l)$ for some $l$.
\item Realization of every element of $K(p)$ by a germ in
the intersection of the $\E^{(M^l)}$ is equivalent to
$p\subsmall\Le(W^l)$ for every $l$, with $W^l$ from
\eqref{eq:meet}.
\end{enumerate}
In either case there are $U$ satisfying \eqref{eq:tail} and
$h_d>0$ such that, for every closed $A\subset\R^d$, there is
a bounded linear extension
\begin{equation}\label{eq:boxext}
                    \J[p;A]\longrightarrow\mcB(U,h_d).
\end{equation}
In \textup{(i)} one can take $U=M^l$ for the chosen $l$,
and the union may be of arbitrary cardinality.
In \textup{(ii)} one can take $U\subsmall M^l$ for every $l$
simultaneously. The target weight is independent of $A,d$.
In either case it suffices that a single germ in the
indicated class have all its derivatives at zero at least
the corresponding entries of $p$.
\end{theorem}

\begin{proof}
Necessity in (i) is Proposition~\ref{prop:box}. For (ii),
each finite intersection of the target classes reduces to
$\E^{(W^l)}$ by Lemma~\ref{lem:finite}, so necessity follows
from the second part of the proposition. Conversely, in (ii)
use Theorem~\ref{thm:select} on the $W^l$ to obtain $U$.
In both cases $p\subexp\Le(U)$, so that
$\J[p;A]\hookrightarrow\J(\Le(U),h;A)$ for some $h>0$.
Theorem~\ref{thm:step} gives \eqref{eq:boxext}, which in
particular realizes the prescribed sequences at one point.
\end{proof}

Here a germ in an intersection can be taken on a common
neighbourhood. Even the weaker hypothesis that each finite
family can be handled by a common germ suffices in (ii).
For termwise decreasing $M^l$ we just have $W^l=M^l$.

\begin{corollary}\label{cor:common}
Suppose the target is an intersection as in
Theorem~\ref{thm:boxes}\textup{(ii)}. If each of the boxes
$K(p^m)$, $m\ge1$, is realizable at a point, then for every
closed $A$ there is \emph{one} linear extension on the span of
the $\J[p^m;A]$ with values in one $\mcB(U,h_d)$ as in
\eqref{eq:boxext}, bounded on each of the indicated normed
spaces.
\end{corollary}
\begin{proof}
List all bounds $(a^{-k}\Le_k(W^l))_k$, $a,l\ge1$ integers,
as $q^1,q^2,\ldots$. For every $m,i$ there is $B_{mi}\ge1$
with $p^m\le B_{mi}q^i$. Split these constants by setting
\[
       D_m=\max_{i\le m} B_{mi},\qquad
       E_i=\max_{m\le i} B_{mi}.
\]
Then $B_{mi}\le D_m E_i$ for all $m,i$. Thus
$p_k=\sup_m p^m_k/D_m$ is finite and $p^m\le D_m p$ for
each $m$. Since $p\le E_i q^i$ for each $i$, we have
$p\subsmall\Le(W^l)$ for all $l$. Apply
Theorem~\ref{thm:boxes}.
\end{proof}

This corollary distinguishes a countable collection of fixed
bounds from all bounds defining a Beurling space. In particular
it does not supply a continuous linear extension on every full
Beurling class.
\subsection{The solid core and random signs}

For a vector space $X$ of sequences, its solid core consists of
the $x$ for which $\lambda x\in X$ for every bounded sequence
$\lambda$, with coordinatewise multiplication. For Borel images
compare \cite[Section 4.1]{ES}, in particular the computation
of the core in the quasianalytic case.

\begin{corollary}\label{cor:signs}
Let $X$ be the image of the Borel map for germs in either
case of Theorem~\ref{thm:boxes}, using an increasing countable
union in \textup{(i)}. Then
\[
               x\in\operatorname{core}(X)
                    \quad\Longleftrightarrow\quad |x|\in X .
\]
In particular for a single $M$ this core consists precisely of
$|x|\subexp\Le(M)$ or $|x|\subsmall\Le(M)$ in the Roumieu
or Beurling case, respectively.

If $p=(p_j)_{j\ge0}$ is nonnegative and $p\notin X$, then
for \emph{every} fixed sequence $z$,
\[
      \{\varepsilon\in\{-1,1\}^{\N}:
                     (z_j+\varepsilon_j p_j)_j\in X\}
\]
is meagre and has outer probability zero for independent fair
signs. Moreover the images of $(r^j p_j)_j$, $0<r<1$, in
$\R^{\N}/X$ are linearly independent.
\end{corollary}
\begin{proof}
The equivalence follows from Theorem~\ref{thm:boxes} by taking
$p=|x|$ and rescaling bounded multipliers. To prove the
assertion about signs, first fix $M,T,B,h$ and consider
realizations by functions satisfying $|f^{(j)}|\le B h^j M_j$
on $[0,T]$. Take any finite set $I$ of indices $n\ge1$ with
\[
             R_{n-1}\le16hT,\qquad
             p_n>3B(16h)^n\Le_n(M).
\]
Choose $m\ge\max I$ so that $4R_m\le R_{n-1}$ for all $n\in I$.
Among sign prefixes through $m$, fix every sign outside $I$.
The choices on $I$ admitting a realization, even allowing
unspecified derivatives after $m$, form an antichain. Indeed
two distinct comparable choices would give by subtraction a
function with bounds $2B h^j M_j$, nonnegative derivatives
at zero through $m$, and derivative $2p_n$ there for some
$n\in I$. This contradicts Lemma~\ref{lem:mono}.

By Sperner's theorem \cite{Sperner}, for $l=|I|$ the
fraction of admissible prefixes is at most
$2^{-l}\binom{l}{\lfloor l/2\rfloor}$. This follows also by
observing that a uniformly random maximal chain contains at
most one member of the antichain and hits each given subset
with probability at least $1/\binom{l}{\lfloor l/2\rfloor}$.
The bound is $O(l^{-1/2})$ by Stirling's formula.
If arbitrarily large such $I$ exist, the closure of the
admissible sign set has measure zero by the cylinder bounds,
hence has empty interior.

In (i), $p\not\subexp\Le(M^l)$ for every $l$, so we can
take arbitrarily large $I$ for each choice of $l,B,h,T$.
Use integer $B,h,1/T$. In (ii) there is a finite intersection
weight $W^l$ with $p\not\subsmall\Le(W^l)$. Fix $h$ small
enough that the second strict inequality above holds infinitely
often for every $B$, using $M=W^l$. Apply
Lemma~\ref{lem:finite} and take integer $B,1/T$.

Finally a nonzero finite linear combination of the indicated
sequences, after a change of sign and division by the largest
contributing $r^j$, dominates a positive constant times $p$
at all sufficiently late indices. The image is invariant
under dilation and contains all finitely supported sequences.
Membership of the combination in $X$ would therefore imply
$p\in X$ by Theorem~\ref{thm:boxes}.
\end{proof}

\section{Localization and the sequence theorem}\label{sec:local}

We record a general passage to closed sets. Call a space
$\mathcal P$ of scalar sequences solid if it contains $v$
whenever $u\in\mathcal P$ and $|v_k|\le|u_k|$ for all $k$.
Use the source fields for which $p(F;K)\in\mathcal P$ on
every compact $K\subset A$.

\begin{theorem}\label{thm:solid}
Let $\mathcal P$ be solid. Use either of the following target
classes on open sets.
\begin{enumerate}
\item On each compact subset, use bounds $C h^j M^l_j$
with $C,h>0$ and $l$ depending on the compact subset,
where $M^l$ is a termwise nondecreasing sequence of weights
satisfying \eqref{eq:tail}.
\item On each compact subset, require such bounds for every
$l\ge1$ and $h>0$ with a suitable $C$, where $(M^l)_{l\ge1}$ is any
countable family as in Theorem~\ref{thm:boxes}.
\end{enumerate}
If each sequence in $\mathcal P$ can be realized at the origin
by a one-dimensional germ of the target class, every source
field on every closed set has an extension in the target class.
The converse holds by restriction to the one-point problem.
\end{theorem}

\begin{proof}
For a compact $K\subset A$ use $p=p(F;K)$. By solidity,
$K(p)\subset\mathcal P$. The hypothesis on germs implies
the corresponding hypothesis of Theorem~\ref{thm:boxes}.
In (i) simply restrict each germ to a compact interval
about zero. We get an extension $f_K$ on $\R^d$ of the
field on $K$.

For the localization in (i), take $U=M^1$. In (ii), apply
Theorem~\ref{thm:select} with zero profile to the $W^l$
in \eqref{eq:meet} to find a common $U\subsmall M^l$.
There is a locally finite partition $(\theta_a)_{a\in\Z^d}$
of class $\E^{(U)}$, each function compactly supported in
$a+(-2,2)^d$. Indeed translate a cutoff from Lemma~\ref{lem:cut}
equal to one on $[-1,1]^d$ and use the products of previous
complements as in Lemma~\ref{lem:partition}. Set
\[
              K_a=A\cap(a+[-2,2]^d),\qquad
              f=\sum_{a\in\Z^d}\theta_a f_{K_a}.
\]
Every derivative of $f$ on $A$ has the prescribed value by
the product rule and the partition identity. Each compact
subset meets only finitely many supports. In (i), take the
largest of the finitely many target indices there, and in
(ii) use each index and every scale. Log-convexity gives
the product bounds in both cases.
\end{proof}

We used multiplication only after extending the data. Hence
the source needs no property concerning products.

\begin{proof}[Proof of Theorem~\ref{thm:seq}]
The one-point assertion of Roumieu type gives \eqref{eq:major},
which implies $P\subexp\Le(M)$ by Proposition~\ref{prop:box}.
For the Beurling assertion take all $p\subsmall P$. If
$P\not\subexp\Le(M)$, there are $k_i\uparrow\infty$ with
$(P_{k_i}/\Le_{k_i}(M))^{1/k_i}\to\infty$. Take $p_{k_i}$
equal to $\Le_{k_i}(M)$ and $p_k=0$ elsewhere. Then
$p\subsmall P$ but $p\not\subsmall\Le(M)$, contradicting
Proposition~\ref{prop:box}.

Conversely, $P\subexp\Le(M)$ gives $p\subexp\Le(M)$ for
every $p\subexp P$ and $p\subsmall\Le(M)$ for every
$p\subsmall P$. Apply Theorem~\ref{thm:boxes} and
Theorem~\ref{thm:solid} to the solid sequence spaces
$|u|\subexp P$ and $|u|\subsmall P$. This proves both
extension assertions.
\end{proof}

\begin{remark}\label{rem:top}
For a countable union of increasing source bounds $p^m$ on
a compact set, use the locally convex inductive limit of
$\J[p^m;K]$. A linear map out of this space is continuous
if it is continuous on each step. On closed sets use the
projective limit over compact restrictions. Thus if the
target is as in Theorem~\ref{thm:solid}\textup{(ii)}, and
the boxes $K(p^m)$ are realizable, Corollary~\ref{cor:common}
makes the localization in Theorem~\ref{thm:solid} continuous linear.
Indeed fix the partition once, apply the common operators on
the $K_a$ and use a finite sum of continuous maps for every
target seminorm on a compact subset of $\R^d$.
\end{remark}

\subsection{Vector-valued fields}

\begin{corollary}\label{cor:vector}
Theorem~\ref{thm:step} holds, with the same constant, for
fields taking values in any real Banach space. In particular
the equivalences for sequences and weight functions, including
\eqref{eq:smallop}, hold for a nonzero Banach space in place of
the scalar field. The one-germ test \eqref{eq:major} remains a
scalar inequality.

In Theorem~\ref{thm:solid}\textup{(ii)} the scalar one-point
hypothesis even suffices for fields with values in a Fr\'echet
space $Y$. Impose the source condition on the profile for each
continuous seminorm of $Y$, and require the target bounds for
each such seminorm.
\end{corollary}
\begin{proof}
For a Banach space, use the same finite sums at each exterior
point. The estimates, in particular \eqref{eq:translate}, use
only triangle inequalities for the coefficients. Differentiation
at the boundary follows from the same segment argument.
Necessity follows by using a fixed vector and a continuous
functional taking value one on it.

For the last assertion take a sequence of defining seminorms
$q_m$. On each $K_a$ the profiles computed with $q_m$ form a
countable family covered by Corollary~\ref{cor:common}.
Choose the common weight and scale as there. Apply the formula
of Theorem~\ref{thm:step} to the $Y$-valued coefficients, so
the functions in the Banach completions of $Y/\ker q_m$ are
given by the very same formula. All candidate derivatives,
including those on the closed set, have values in $Y$.
Convergence of difference quotients and continuity can be
tested in the defining seminorms. The target bounds follow
for each $q_m$, and localization is unchanged.
\end{proof}

\section{Arbitrary intersections and a test on the whole line}\label{sec:all}

Countability can be dropped if we test on the whole line.
In this section alone we also allow quasianalytic targets.
Let $\mathcal T$ be the intersection of any nonempty family of
classes $\E^{\{M^a\}}$ or $\E^{(M^a)}$, possibly of both types.
Each $M^a$ is positive, normalized and log-convex. Assume
that the target classes contain the analytic germs, by imposing
\[
  j!\subexp M^a_j\ \text{in the Roumieu case},\qquad
  j!\subsmall M^a_j\ \text{in the Beurling case}.
\]
Here and below a comparison with $j!$ is a comparison of
sequences. Call a positive normalized log-convex weight $U$
\emph{compatible} if $U\subexp M^a$ for every Roumieu target
and $U\subsmall M^a$ for every Beurling target. Thus
$\E^{\{U\}}\subset\mathcal T$. Call a nonnegative sequence
$p$ \emph{entire} if $(p_j/j!)^{1/j}\to0$.

\begin{theorem}\label{thm:whole}
For any $p$ the following are equivalent.
\begin{enumerate}
\item There is $f\in\mathcal T(\R)$ with $f^{(j)}(0)\ge p_j$
for all $j$.
\item Either $p$ is entire, or there is a compatible
nonquasianalytic $U$ with $p\subexp\Le(U)$.
\item For every closed $A\subset\R^d$ in every dimension
there is a linear extension of $\J[p;A]$ into
$\mathcal T(\R^d)$, bounded for each target derivative
seminorm in the Beurling classes and into some step on each
compact set in each Roumieu class.
\end{enumerate}
If there is a compatible nonquasianalytic weight, a common
germ suffices in \textup{(i)}.
\end{theorem}

The key is to get a single sequence from one given function.
The bounds for different targets need not be uniform.

\begin{lemma}\label{lem:recover}
If $f$ belongs to $\mathcal T$ on an open interval about
$[-R,R]$, $R>0$, there is a compatible $U$, $j!\subexp U_j$, such
that $f$ is of class $\{U\}$ on $(-R,R)$.
\end{lemma}
\begin{proof}
We first check composition with an analytic inner function
$v$. Work on a compact interval where $|v^{(q)}|/q!\le C^q$
for $q\ge1$ and $|f^{(i)}|\le Bh^i M_i$ on the range.
By composition of finite Taylor polynomials, for $j\ge1$,
\[
  |(f\circ v)^{(j)}|
      \le B C^j\sum_{i=1}^j
               \binom{j-1}{i-1} h^i\,\frac{j!}{i!}\,M_i .
\]
The binomial counts ordered compositions of $j$. If
$j!\subexp M_j$, then $\mu_j\ge M_j^{1/j}\ge c j$ for some
$c>0$. Thus $(j!/i!)M_i\le c^{i-j} M_j$ and the sum gives a
Roumieu bound. If $j!\subsmall M_j$, then $\mu_j/j\to\infty$,
so for any $\epsilon>0$ we have
$(j!/i!)M_i\le C_\epsilon\epsilon^{j-i} M_j$ uniformly in
$i\le j$. Taking $h=\epsilon$ gives a Beurling bound for
Beurling data. These estimates are global when the input
bounds are global.

Apply this to $g(t)=f(R\sin t)$. All its derivative bounds
hold on the whole line. Put
\[
        X_j=j!+\|g^{(j)}\|_\infty,\qquad
        U=\operatorname{lc}(X/X_0).
\]
Since $j!/X_0\le U_j\le X_j/X_0$, $U$ is compatible and
dominates the factorial up to exponential factors. The
supporting-line and interpolation argument following
\eqref{eq:kol} applies verbatim to $X/X_0$, whose roots tend
to infinity. In detail, at a contact order $j$ the bound is
$X_0 U_j$. Between adjacent contacts $a,a+m$, applying
\eqref{eq:kol} as there gives, at $j=a+b$,
\[
 \|g^{(j)}\|_\infty
       \le 2 (2e^2)^b X_a^{1-b/m} X_{a+m}^{b/m}
       =2(2e^2)^b X_0 U_j.
\]
Hence $g$ is of class $\{U\}$. Compose with $\arcsin(x/R)$
to obtain the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:whole}]
Suppose (i) holds and $p$ is not entire. Choose $t>0$ with
$\sup_j p_j t^j/j!=\infty$. Take $R>t$ in
Lemma~\ref{lem:recover}. If $U$ were quasianalytic,
Remark~\ref{rem:qa} would bound that supremum by $f(t)$.
Thus $U$ is nonquasianalytic. Proposition~\ref{prop:box}
gives (ii).

In (ii) the case of a compatible $U$ follows from
Theorem~\ref{thm:step}. For entire $p$ fix one $a\in A$,
taking the zero map if $A$ is empty. The series
\[
               \sum_{\alpha\in\N^d}
                   F^\alpha(a)(z-a)^\alpha/\alpha!
\]
converges absolutely and locally uniformly on $\C^d$, with
bounds on compact sets proportional to the norm of $F$.
Indeed the majorant for degree $j$ on a polydisc of radius
$r$ is $\|F\| p_j (dr)^j/j!$. The remainders in
\eqref{eq:jet} tend to zero for every fixed derivative at
every other point of $A$, since $k!/(k-j)!\le k^j$.
Thus restriction to $\R^d$ extends $F$. Cauchy's inequalities
give the required bounds. This proves (iii), which implies
(i) by taking one point. Finally, with a compatible
nonquasianalytic weight a germ in $\mathcal T$ can be
multiplied by a common cutoff from Lemma~\ref{lem:cut} and
extended by zero.
\end{proof}

\begin{corollary}\label{cor:whole}
For any solid source space $\mathcal P$ as in
Theorem~\ref{thm:solid}, extension of all its fields to
$\mathcal T$ on every closed set is equivalent to
\textup{(i)} of Theorem~\ref{thm:whole} for every nonnegative
$p\in\mathcal P$.
\end{corollary}
\begin{proof}
Necessity follows by taking one point. If every nonnegative
$p\in\mathcal P$ is entire, the series in the preceding
proof works for an arbitrary field by testing at one anchor
and on each two-point set containing it. Otherwise there is
a compatible nonquasianalytic weight. Use it to localize as
in Theorem~\ref{thm:solid}, applying
Theorem~\ref{thm:whole} to each compact profile. Finite sums
and products are taken within each target class.
\end{proof}

\begin{example}\label{ex:uncountable}
The whole line matters even if every individual target is
nonquasianalytic. Take the intersection of the Beurling
classes for \emph{all} weights satisfying \eqref{eq:tail}
and let $p_j=j!$. The germ $1/(1-x)$ realizes $p$ in the
intersection. Every countable subfamily admits a common
cutoff, hence a global realization. But no nonquasianalytic
$U$ is compatible with the whole family. Indeed
$U_j^{1/j}/j\to\infty$. Choose $0=k_0<k_1<\cdots$ with
$U_{k_m}^{1/k_m}\ge m^4 k_m$ and take
$\mu_i=m^2 k_m$ for $k_{m-1}<i\le k_m$. Then
$\sum 1/\mu_i\le\sum 1/m^2$ while
$M_{k_m}^{1/k_m}\le m^2 k_m$, so even $U\subexp M$ fails.
Theorem~\ref{thm:whole} excludes global realization of $p$
since $p$ is not entire.
\end{example}

\section{The Beurling question for weight functions}\label{sec:bmt}

We use the conventions of \cite[Section 2]{RB}. A weight
function $\omega:[0,\infty)\to[0,\infty)$ is continuous and
nondecreasing, vanishes at zero, satisfies
\[
       \omega(2t)=O(\omega(t)),\qquad \log t=o(\omega(t))
                                   \qquad(t\to\infty),
\]
and has $\varphi_\omega(x)=\omega(e^x)$ convex. We can and do
assume $\omega=0$ on $[0,1]$, replacing it by
$(\omega-\omega(1))_+$ if needed. A bounded change of the
weight has no effect on the classes or on \eqref{eq:S}.

For $\rho>0$ let
\[
          W^\rho_j=\sup_{t>0} t^j e^{-\omega(t)/\rho}
              =\exp\big(\varphi_\omega^*(\rho j)/\rho\big),
 \qquad \varphi_\omega^*(y)=\sup_{x\ge0}(xy-\varphi_\omega(x)).
\]
These sequences are normalized and log-convex, have roots
tending to infinity, and increase termwise with $\rho$.
Write $S^\rho$ and $T^\rho$ for the corresponding sequences
of $\sigma$ and $\tau$.

For a Whitney field on $A$, the Beurling condition is that on
each compact $K\subset A$ the profile be bounded by
$C_{K,\rho} W^\rho$ for every $\rho>0$. For the Roumieu
condition take some $\rho>0$ on each $K$. Thus these are the
estimates (2.5) and (2.6) of \cite{RB}, with $k=p+1$ in the
remainder estimate. Use the same conventions for bounds on
functions, omitting the remainders, and take the projective
and inductive limits as in Remark~\ref{rem:top}.

These classes are precisely the intersection and union classes
in Theorem~\ref{thm:solid} with sequences $W^{1/l}$ and $W^l$,
respectively, whenever the targets are nonquasianalytic.
Indeed, for any $b\ge1$ choose $D\ge1$ such that
$\omega(bt)\le D(1+\omega(t))$ by doubling. Then
\begin{equation}\label{eq:absorb}
                 b^j W^\rho_j\le e^{1/\rho} W^{D\rho}_j .
\end{equation}
This absorbs arbitrary geometric factors in either system
of bounds, and also shows that a change of the norm used
for distances is harmless.

\subsection{From the integral condition to extension}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:bmt}]
Assume \eqref{eq:S}. For $M=W^\rho$ we have
\begin{equation}\label{eq:easy}
          \Om_M(t)\le\omega(t)/\rho,\qquad
          \kap_M(t)\le\kappa_\omega(t)/\rho .
\end{equation}
In particular all these $M$ are nonquasianalytic.

For Roumieu data, given $\delta>0$ take $\rho\ge C\delta$
with $C$ from \eqref{eq:S}. Then
$\kap_M(t)\le C/\rho+\sigma(t)/\delta$, giving
\[
                  S^\delta_k\le e^{C/\rho} Q_k(M)
                                     \le e^{C/\rho}\Le_k(M).
\]
For Beurling data, fix $\rho>0$ and any $a>0$. By doubling
of $\sigma$ and \eqref{eq:S} there is a constant $D>0$
depending on $\rho,a$ with
$\kap_M(t/a)\le D(1+\sigma(t))$. Hence for $\delta\le1/D$,
\begin{equation}\label{eq:anyscale}
                   S^\delta_k\le e^D a^k Q_k(M)
                                    \le e^D a^k\Le_k(M).
\end{equation}
Thus on each compact set the Beurling profile is
$\subsmall\Le(W^\rho)$ for every $\rho$. Apply
Theorem~\ref{thm:boxes} with the increasing family $W^l$ for
Roumieu data and the decreasing family $W^{1/l}$ for Beurling
data. The localization in Theorem~\ref{thm:solid} proves
both assertions on closed sets.

If $\sigma=o(\tau)$, then for every $m\ge1$ and $\delta>0$
we have $\sigma(t)/\delta\le\tau(t)/m+C_{m,\delta}$, so
$T^m_k\le e^{C_{m,\delta}} S^\delta_k$. By \eqref{eq:anyscale}
each $T^m\subsmall\Le(W^{1/l})$ for all $l$. Use
Corollary~\ref{cor:common} and Remark~\ref{rem:top} with
$p^m=T^m$ to obtain \eqref{eq:smallop}.
\end{proof}

In this direction, if the classes are defined by the displayed
suprema for their sequences, the argument uses only nonnegative
nondecreasing weights vanishing on $[0,1]$, doubling at infinity
and growing faster than $\log t$. Neither convexity in the
logarithmic variable nor sublinear growth is needed. We will
use both in the converse.

\subsection{Recovering the condition at one point}

The necessity in Theorem~\ref{thm:bmt} is part of the
one-point theorem \cite[Theorem 6.4]{NRS}. We give a direct
verification to make the quantitative connection to
\eqref{eq:L} explicit. The only rounding required is the
following elementary bound.

\begin{lemma}\label{lem:round}
Suppose $\gamma(t)\ge0$ is nondecreasing on $(0,\infty)$,
convex in $\log t$, with $\gamma(0+)=0$ and
$\log t=o(\gamma(t))$ at infinity. Put
$Y_j=\sup_{v>0} v^j e^{-\gamma(v)}$. Then for $t\ge1$,
\[
          \gamma(t)-\gamma(1)-\log t
                         \le\Om_Y(t)\le\gamma(t).
\]
\end{lemma}
\begin{proof}
Choose a supporting slope $p\ge0$ of $x\mapsto\gamma(e^x)$
at $\log t$ and put $j=\lfloor p\rfloor$. For $v\ge1$,
$j\log v-\gamma(v)\le p\log t-\gamma(t)$, and for $v<1$
the left side is nonpositive. Since
$p\log t-\gamma(t)\ge-\gamma(1)$, we get
$\log Y_j\le p\log t-\gamma(t)+\gamma(1)$. Test at $j$
in the definition of $\Om_Y$. The upper bound is immediate.
\end{proof}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:bmt}]
Assume just the extension assertion at the origin in one
dimension, in either type. For each $\delta>0$,
\[
                        (S^\delta_k/k!)^{1/k}\longrightarrow\infty,
\]
by testing at $t=Bk$ for arbitrary $B>0$ and using
$\sigma(t)=o(t)$. Thus there is a Beurling box $K(p)$ with
$(p_k/k!)^{1/k}$ unbounded. For instance choose $k_m$
increasing with $S^{1/m}_{k_m}\ge m^{k_m} k_m!$, set
$p_{k_m}=m^{k_m} k_m!$ and take zero elsewhere.

For Roumieu data realize the single sequence $S^1$.
By Remark~\ref{rem:qa} and Proposition~\ref{prop:box} we get
a nonquasianalytic $M=W^\rho$ with $S^1\subexp\Le(M)$.
For Beurling data realize $p$ at the fixed target $M=W^1$
to see likewise that $M$ is nonquasianalytic. In this case too there exists
$\delta>0$ with
\begin{equation}\label{eq:onesource}
                          S^\delta\subexp\Le(M).
\end{equation}
Otherwise for each $m$ choose successively larger $j_m$ with
$S^{1/m}_{j_m}\ge\Le_{j_m}(M)$. The profile equal to
$\Le(M)$ on those indices and zero elsewhere defines a
Beurling box since $S^{1/m}$ decreases with $m$. Its
realization would contradict Proposition~\ref{prop:box}(ii),
using \eqref{eq:absorb} for the target.

Apply Lemma~\ref{lem:round} first to $\omega/\rho$ and
integrate. For $t\ge1$ we get
\[
                 \kappa_\omega(t)/\rho
                       \le \kap_M(t)+\log t+1 .
\]
Apply the lemma next to $\kap_M$, which has the required
properties by \eqref{eq:b} or its integral definition.
By \eqref{eq:dual} and \eqref{eq:onesource} there is $D\ge1$
such that $S^\delta_j\le D^{j+1} Q_j(M)$. Consequently,
\[
 \kap_M(t)\le\Om_{Q(M)}(t)+\kap_M(1)+\log t
       \le \log D+\sigma(Dt)/\delta+\kap_M(1)+\log t.
\]
Doubling and $\log t=o(\sigma(t))$ give \eqref{eq:S} for
$t\ge1$, and monotonicity gives it on the remaining interval.
\end{proof}

\begin{example}\label{ex:log}
Take weights equal for large $t$, up to additive constants, to
\[
              \omega(t)=\frac{t}{(\log t)^\alpha},\qquad
              \sigma(t)=\frac{t}{(\log t)^{\alpha-1}},
                      \qquad \alpha>1 .
\]
To normalize, start each formula at a sufficiently large $T$,
subtract its value at $T$ and put zero below $T$. The functions
in the logarithmic variable are then convex. We have
$\kappa_\omega(t)=\sigma(t)/(\alpha-1)+O(1)$ at infinity,
whereas $\int_1^\infty\omega(tu)\dd u/u^{1+r}$ is infinite
for every $0<r<1$ and every $t>0$. The Beurling extension in
Theorem~\ref{thm:bmt} therefore applies at an endpoint that
cannot be reached by taking any fixed $r<1$.
\end{example}

\section{Prescribing values with vanishing derivatives}\label{sec:flat}

Here is a trace problem in which the tail in \eqref{eq:order}
has a direct interpretation. Given values $u$ on a compact
set $A$, require an extension $f$ with $D^\alpha f=0$ on $A$
for all $|\alpha|\ge1$. Define, for $s>0$,
\begin{equation}\label{eq:flat}
 H_V(s)=\inf_{j\ge0} V_j s^j/j!,\qquad
                 G_M(s)=2^{-n(s)} H_M(s).
\end{equation}
The two factors in $G_M$ reflect propagation from one endpoint
and Taylor's inequality, respectively.

\begin{theorem}\label{thm:flat}
Let $M$ satisfy \eqref{eq:tail}. The indicated extension with
$f\in\E^{\{M\}}(\R^d)$ exists if and only if
\begin{equation}\label{eq:trace}
           |u(x)-u(y)|\le C G_M(h\maxnorm{x-y})
                            \qquad(x,y\in A,\ x\ne y)
\end{equation}
for some $h,C>0$. For $\E^{(M)}$ the condition is that
\eqref{eq:trace} hold for every $h>0$ with some $C=C_h$.
In both statements one can equivalently use $H_{\Le(M)}$ or
$H_S$ with $S$ as in \eqref{eq:desc}.
\end{theorem}

While $G_M$ is comparable to the other tests after dilation,
it displays the two effects separately.

\begin{lemma}\label{lem:flat}
For every $s>0$,
\begin{equation}\label{eq:squeeze}
          H_{\Le(M)}(s/(2e))\le G_M(s)
                     \le H_S(8s)\le H_{\Le(M)}(8s).
\end{equation}
\end{lemma}
\begin{proof}
Write $n=n(s)$. For $j\ge n$, using the $j$th term in the
first infimum gives a bound $2^{-n}M_j s^j/j!$. For $j<n$,
use $\Le_n(M)\le M_j(n/s)^{n-j}$ and
$n^{n-j}j!/n!\le e^n$ to obtain the same bound using the
$n$th term. This proves the first inequality.

The last inequality follows from Theorem~\ref{thm:desc}.
Finally $1/H_S(8s)$ is the product of $\tau_i/(8s)$ over the
initial segment where $\tau_i>8s$. For $i>2n$ we have
$(i-n)/\mu_i\le R_n<s$, so $\tau_i\le3s$. For $i\le2n$,
$\tau_i\le2n/\mu_i+s$ by splitting the tail at $n$ if
$i\le n$ and using $n+1\le2n$ in that case.
Hence each contributing index has $\tau_i\le4n/\mu_i$. If
there are $j$ such indices and $n>0$, then
\[
             \frac1{H_S(8s)}
                \le\frac{(n/(2s))^j}{M_j}
                \le\frac{e^{n/2}}{H_M(s)} .
\]
Here $H_M(s)>0$ since $\mu_i/i\to\infty$. For $n=0$ the
product is empty. This proves the middle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flat}]
Take $f$ as required, with derivative bounds $B a^j M_j$ on
a compact neighbourhood of the convex hull of $A$. Restrict
$f-f(x)$ to the segment from $x$ to $y$, parametrized at
unit speed for the maximum norm, obtaining a function $g$
on $[0,r]$, $r=\maxnorm{x-y}$. It is flat at zero, and
$|g^{(j)}|\le2B b^j M_j$, $b=da$, by the multinomial formula.
Take $s=8br$ and $n=n(s)$. For $n>0$, $4br<R_{n-1}$.
Lemma~\ref{lem:bang} used with $n-1$ on every subsegment
starting at zero gives
\[
               |g^{(j)}|\le 4B\,2^{-n}(2b)^j M_j.
\]
This also holds for $n=0$. Taylor's inequality at order $j$
with zero lower derivatives at zero, or the function bound
when $j=0$, gives
\[
                |g(r)|\le4B\,2^{-n} H_M(s).
\]
The Beurling case allows $a$ arbitrarily small.

Conversely, \eqref{eq:trace} implies continuity and boundedness
on $A$ since $G_M(s)\le M_1s$. By \eqref{eq:squeeze} the
field $F^0=u$, $F^\alpha=0$ for $|\alpha|>0$ satisfies
\eqref{eq:value}--\eqref{eq:jet} for $P=\Le(M)$ with scale
$8h$ and a suitable prefactor. All the remainders except those
of order $|\alpha|=0$ vanish. Theorem~\ref{thm:seq} completes
the proof in both cases. The alternative tests follow by
rescaling in \eqref{eq:squeeze}.
\end{proof}

The extension theorem thus accounts for the loss on the
two-point problem by the same optimal growth sequence as on
the one-point problem for arbitrary derivatives. In the
two-point formulation the constants are uniform in the
underlying set once the bound on the values is included.

\section{Separate and simultaneous extensions}\label{sec:meet}

For finitely many target weights $M^1,\ldots,M^l$ let $W=W^l$
be the weight in \eqref{eq:meet}. When can one extend into the
intersection if extension into each class separately is possible?
The answer depends on how the source bound is regularized.
We show that log-convexification \emph{after division by the
factorial} gives the exact rule. We write $U\asymp_{\exp} V$
for $U\subexp V$ and $V\subexp U$.

\begin{theorem}\label{thm:meet}
Write $S^i=S(M^i)$ and let $D$ be given by
\[
          D_k=k!\left(\operatorname{lc}
                  \left(\min_{1\le i\le l} S^i_j/j!\right)_{j\ge0}
                      \right)_k ,
\]
where $\operatorname{lc}$ denotes the greatest log-convex
minorant. Then
\begin{equation}\label{eq:meetdesc}
        (4el)^{-k}D_k\le S_k(W)\le(4e)^k D_k.
\end{equation}
For either type, extension of all fields of class $P$ into
the intersection is equivalent to $P\subexp D$. If $P_k/k!$
is log-convex, separate extendibility suffices. In the
Beurling case this last assertion also holds for countably
many targets.
\end{theorem}

\subsection{Measuring the excess over a constant}

For $B\ge0$ put
\[
              J_M(B)=\int_0^\infty
                          (\Om_M(v)-B)_+ \,\frac{\dd v}{v^2}.
\]
The function $J_M$ is continuous, strictly decreasing from
$R_0$ to zero. These assertions follow from \eqref{eq:b},
dominated convergence and unboundedness of $\Om_M$.
If $\Om_M(t)=B$ and $m=\#\{j:\mu_j\le t\}$, then
\begin{equation}\label{eq:excess}
          s:=J_M(B)=\frac{\kap_M(t)-\Om_M(t)}{t}
                =\frac mt+R_m,\qquad e^{-B}=M_m/t^m.
\end{equation}
Indeed $\Om_M$ is nondecreasing, so we can integrate starting
at $t$. The remainder of the identity follows by summing
\eqref{eq:b}.

\begin{lemma}\label{lem:excess}
With $s=J_M(B)$ one has
\begin{equation}\label{eq:excessbounds}
               H_{S(M)}(s/(2e))\le e^{-B}\le H_{S(M)}(2s).
\end{equation}
\end{lemma}
\begin{proof}
For $i\le m$ we have
$\tau_i\le(m+1)/\mu_i+R_m\le 2st/\mu_i$.
For $i>m$, since $(i-m)/\mu_i\le R_m-R_i$, we have
$\tau_i\le m/t+R_m+1/\mu_i\le2s$.
Thus
\[
           1/H_{S(M)}(2s)
                 =\prod_i\max(1,\tau_i/(2s))\le t^m/M_m .
\]
For the other inequality assume $m>0$, the case $m=0$ being
immediate. Choose $k=\max(m,\lceil ts/2\rceil)$.
If $k>m$, then
$R_{k-1}\ge s-(k-1)/t\ge s/2$. Thus
$S_k(M)\le\Le_k(M)\le M_m(2k/s)^{k-m}$, also true for $k=m$.
It follows that
\[
 H_{S(M)}(s/(2e))\le M_m(s/(2k))^m\,\frac{(k/e)^k}{k!}
                       \le M_m/t^m .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:meet}]
Since $\Om_W=\max_i\Om_{M^i}$ we have
\[
              \max_i J_{M^i}(B)\le J_W(B)\le\sum_i J_{M^i}(B).
\]
Put $s=J_W(B)$. Some $J_{M^i}(B)$ is at least $s/l$, and
all are at most $s$. By \eqref{eq:excessbounds},
\begin{align*}
 \min_i H_{S^i}(s/(2el))&\le e^{-B}\le H_{S(W)}(2s),\\
 H_{S(W)}(s/(2e))&\le e^{-B}\le\min_i H_{S^i}(2s).
\end{align*}
The outer comparisons hold for every $s>0$, since beyond
$J_W(0)$ both right sides are one.

Taking a log-convex minorant preserves the infima of
$v_j x^j$ for $x>0$, by the dual formula in Section~\ref{sec:dual}.
All sequences here after division by $j!$ have roots tending
to infinity. Hence $H_D=\min_i H_{S^i}$ and for
$V=D,S(W)$ we have $V_k/k!=\sup_{x>0} H_V(x)/x^k$.
The two comparisons give \eqref{eq:meetdesc}.

By Lemma~\ref{lem:finite}, in both cases we can reduce
the finite intersection at a point to the class of $W$.
Theorem~\ref{thm:seq} now gives necessity of
$P\subexp\Le(W)$ for simultaneous extension. This condition
suffices since $W\le M^i$ and it is equivalent to $P\subexp D$
by Theorem~\ref{thm:desc} and \eqref{eq:meetdesc}.
If $P_k/k!$ is log-convex and $P\subexp S^i$ for each $i$,
divide $P_k/k!$ by a common geometric bound and use the
defining minorant to get $P\subexp D$. For countably many
Beurling targets apply this to every finite initial family.
Every Beurling profile $p\subsmall P$ then satisfies
$p\subsmall\Le(W^l)$ for every $l$. Theorems~\ref{thm:boxes}
and~\ref{thm:solid} give the assertion.
\end{proof}

\subsection{A counterexample with successive quotient ratios tending to one}

\begin{theorem}\label{thm:cross}
Let $A(j)\ge1$ be any nondecreasing sequence tending to
infinity. There are two target weights $M,N$, with quotients
$\mu,\nu$, satisfying
\[
   \mu_j/j^2,\ \nu_j/j^2\in[1,A(j)],\qquad
   \mu_{j+1}/\mu_j\longrightarrow1,\quad
   \nu_{j+1}/\nu_j\longrightarrow1 ,
\]
where both $\mu_j/j^2$ and $\nu_j/j^2$ are nondecreasing. Take the source $P$ to be
$W=\operatorname{lc}(\min(M,N))$. It too has successive
quotient ratios tending to one, and
$(P_j/(j!)^2)^{1/j}$ is nondecreasing.
For both types, all fields of class $P$ extend separately
into the two classes, but simultaneous extension fails even
at one point.
\end{theorem}

\begin{proof}
Write $\mu_j=j^2 e^{a_j}$ and $\nu_j=j^2 e^{b_j}$.
Use blocks indexed by integers $h\ge1$. Take integers
$m=m_h$ growing at least by squaring, so large that
$A(m)\ge e^{h(h+1)}$, with successive intervals $[m,5hm]$
disjoint and ordered. Put $B=mh$ and $c=h(h-1)$ in this block.
The two exponents start at $c$ and end at $c+2h$. Start with
zero before the first block and hold values constant between
blocks. Within the block use the following ramps, holding
each value constant where no ramp is specified.
\begin{itemize}
\item $a$ increases linearly from $c$ to $c+2h$ on $[3m,5m]$.
\item $b$ increases linearly from $c$ to $c+h$ on $[m,2m]$
and from $c+h$ to $c+2h$ on $[3B,4B]$.
\end{itemize}
The largest increment of either exponent
in a block is $h/m$, which tends to zero. This proves the
assertions on $\mu,\nu$. Moreover
$R_{k-1}(M)\le 2k/\mu_k$ since
$\sum_{j\ge k}1/j^2\le2/k$. Hence
$\Le_k(M)\ge2^{-k}M_k$ by \eqref{eq:clip}, and the same
holds for $N$. This proves separate extension by
Theorem~\ref{thm:seq}.

We show that some constant runs of the quotients of $W$
have endpoints with unbounded ratio. Put
$t=e^{c+h}z^2$ for $B/2\le z\le2B$. Uniformly in this range
as $h\to\infty$,
\begin{equation}\label{eq:ramp}
      \Om_N(t)=2z+\tfrac32 B+o(B),\qquad
      \Om_M(t)=\tfrac72 B+o(B).
\end{equation}
To check this, the last index with $\nu_j\le t$ is
$\lfloor z\rfloor$. In the sum for $\Om_N(t)$ the terms
$2\log(z/j)$ therefore give $2z+O(\log z)$ by Stirling's
formula. The terms $c+h-b_j$ give $mh$ up to $m$ and
$(m-1)h/2$ on the first ramp, apart from an error
$O(c h m_{h-1})=o(B)$ for the earlier blocks. They are zero
after that ramp through $\lfloor z\rfloor$.
For $M$ the last index with $\mu_j\le t$ lies in $[3m,5m]$
since $e^h/h^2\to\infty$. Replacing
$(c+h-a_j+2\log(z/j))_+$ by $(c+h-a_j)_+$ through $5m$
costs $O(m\log h)=o(B)$. The latter sum is
$3mh+(m-1)h/2$ up to the same earlier-block error.
This proves \eqref{eq:ramp}.

By continuity there is $t$ in this range where
$\Om_M(t)=\Om_N(t)$. Denote the two last indices by
$i\in[3m,5m]$ and $j=\lfloor z\rfloor$. The supporting
geometric sequence $t^k\exp(-\Om_W(t))$ touches $W$ at
both $i$ and $j$, by \eqref{eq:meet}. Thus the quotients
of $W$ are constant and equal to $t$ from $i+1$ through $j$,
where $j/i\to\infty$. At $k=2i$ we have
$R_{k-1}(W)\ge(j-k+1)/t$ for all large $h$. Testing at index
$i$ in \eqref{eq:L} gives
\[
          \left(\frac{W_k}{\Le_k(W)}\right)^{1/k}
                \ge\sqrt{\frac{j-k+1}{k}}\longrightarrow\infty .
\]
In fact a single strictly positive jet works for both types.
At the orders $k=2i$ just obtained, take
$p_k=(W_k\Le_k(W))^{1/2}$, and put $p_k=1$ elsewhere.
Then $p\subsmall W$ but $p\not\subexp\Le(W)$. There is no
common Roumieu realization. By Lemma~\ref{lem:finite} this would give
a Roumieu bound with weight $W$, contradicting
Proposition~\ref{prop:box}.
This also excludes a common Beurling realization.

It remains to check regularity of $W$. Write
$\lambda_k=W_k/W_{k-1}$. At a contact $W_k=M_k$ we have
$\lambda_{k+1}\le\mu_{k+1}$ and $\lambda_k\ge\mu_k$,
and similarly at a contact with $N$. Off the contact set
$\lambda_{k+1}=\lambda_k$ by the interpolation description
in Lemma~\ref{lem:finite}. This proves the assertion about
successive quotients. Finally,
\[
             k\log\lambda_k-\log W_k
                       \ge2(k\log k-\log k!)
\]
at a contact by the nondecreasing normalized quotients of the
corresponding original weight. On a segment between contacts
the left side is constant from just after the first contact
through the second, while the right side is increasing. Every
index has a contact at or to its right by \eqref{eq:meet}
and the active-index argument in Lemma~\ref{lem:finite}.
The inequality, rearranged for $k\ge2$, proves the assertion
about roots.
\end{proof}

Thus even regular growth of the roots after division by
$(j!)^2$ cannot replace the log-convex minorant in
Theorem~\ref{thm:meet}.

\par\medskip
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/whitney-extension}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/whitney-extension/Routes.lean}{Formal statements}}\par

\end{document}